\let\JZKernelLabel\label
\documentclass[aps,pra,11pt,notitlepage,tightenlines,nofootinbib,superscriptaddress]{revtex4-2}
\IfFormatAtLeastTF{2023-06-01}{\let\label\JZKernelLabel}{}
\usepackage{newpxtext,newpxmath}

\usepackage{amsthm,amssymb,amsmath,mathtools}
\usepackage[cal=boondox]{mathalfa}
\usepackage{microtype,needspace}
\usepackage[a4paper,hmargin=21mm,top=20mm,bottom=24mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{graphicx,booktabs,ragged2e,xcolor}
\definecolor{PaperTeal}{RGB}{0,110,110}
\usepackage[backref=page,colorlinks=true,linkcolor=PaperTeal,
            citecolor=PaperTeal,urlcolor=PaperTeal]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\makeatletter
\AtBeginDocument{%
  \long\def\@makecaption#1#2{%
    \par\vskip\abovecaptionskip
    \begingroup\normalfont\normalsize\justifying
    \noindent #1: #2\par\endgroup
    \vskip\belowcaptionskip}}
\makeatother

\hypersetup{pdfencoding=auto,
 pdftitle={Arbitrarily delayed violations of additivity of classical capacity},
 pdfauthor={Jinzhao Wang},pdfsubject={Classical communication over quantum channels},
 bookmarksdepth=2}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ch}{\mathcal N}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\DOI}[1]{\mbox{\url{https://doi.org/#1}}}
\newcommand{\bmhead}[1]{\par\noindent\textbf{#1.}\enspace\ignorespaces}
\makeatletter
\let\auto@bib@innerbib\@empty
\makeatother
\AddToHook{env/thebibliography/begin}{\interlinepenalty=10000\relax}
\AddToHook{cmd/bibitem/before}{\raggedright}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\F}{\mathbb F_p}
\newcommand{\E}{\mathbb E}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\wang}[2]{\href{https://hexagonmath.org/pdf/2612.00345v2\#page=#1}{#2}}
\newcommand{\wcite}[2]{\cite[\wang{#1}{#2}]{wang}}
\newcommand{\topic}[1]{\par\noindent\emph{#1.}\enspace\ignorespaces}
\begin{document}
\title{Arbitrarily delayed violations of additivity of classical capacity}
\author{Jinzhao Wang}
\email{wang.jinzhao226@gmail.com}
\affiliation{Zyphra, San Francisco, CA 94105, USA}

\begin{abstract}
Given any positive integers $N$ and $g$, we construct a quantum channel
for which product inputs maximize the Holevo information through
$N$ parallel uses. At every longer blocklength, however, entangled
inputs can exceed the one-use maximum by more than $g$ bits per use.
The minimum output R\'enyi entropy per use also stays constant through
$N$ uses. At every longer blocklength it lies more than $g$ bits below
its one-use value, simultaneously for all orders from zero to an
absolute constant greater than one. For comparison, we construct a
second channel that has the same optimized Holevo information per use
through $N$ uses and keeps that rate at every length. Their classical
capacities thus differ by more than $g$ bits per use. Both channels
are mixtures of unitary conjugations on the same $O(gN^2)$ qubits.
Applying either channel twice in succession sends every input to the
maximally mixed state.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Suppose product inputs maximize the Holevo information for every
block of up to $N$ parallel uses of a quantum channel. How much can
a sender gain per use by entangling the inputs at $N+1$ uses?
For any $N$, the gain can be arbitrarily large and can persist at
every longer blocklength.

Let $\ch$ be a channel, a completely positive, trace-preserving map
between finite-dimensional matrix algebras. The sender encodes each
letter $x$ of a finite alphabet in a state $\rho_x$, a positive
semidefinite matrix of trace one. Write $S(\rho)=-\Tr(\rho\log\rho)$
for the von Neumann entropy in bits, with logarithms to base two
unless we write $\ln$. For letter probabilities $p_x$, the output
ensemble has Holevo information
\[
 \chi_{\rm ens}=S\!\left(\sum_xp_x\ch(\rho_x)\right)
                  -\sum_xp_x S(\ch(\rho_x)).
\]
The maximum $\chi(\ch)$ over ensembles exists by compactness and
Carath\'eodory's theorem applied to the pairs $(\ch(\rho),S(\ch(\rho)))$.

With $k$ parallel uses, the sender can encode each letter in a joint
state of all $k$ inputs. Let $c_k(\ch)$ denote the maximum Holevo information
per use and $C(\ch)$ the unassisted classical capacity, the supremum
of rates achievable with vanishing error. In bits per use,
\[
 c_k(\ch)=\frac{1}{k}\chi(\ch^{\otimes k}),\qquad
 C(\ch)=\sup_{k\ge1}c_k(\ch).
\]
The Holevo--Schumacher--Westmoreland coding theorem~\cite{holevo,sw}
applied to $k$-use blocks gives $C(\ch)\ge c_k(\ch)$. The converse
follows from the Holevo bound~\cite{bound} and Fano's inequality.
Since we can pad any code to a multiple of $k$ uses,
$C(\ch^{\otimes k})=kC(\ch)$ even when $c_k(\ch)>c_1(\ch)$.

A gain over $c_1$ requires entanglement. Repeating an optimal
one-use ensemble gives $kc_1$ bits. For product inputs this is
optimal, since the output entropies add for each signal and the
entropy of the average output is subadditive. The same bound holds
for mixtures of product states. By concavity of entropy, refining
each mixture into its components cannot decrease $\chi_{\rm ens}$.

To see where entanglement helps, return to the two terms in
$\chi_{\rm ens}$. Our channels allow a maximally mixed average output
with every signal attaining the minimum output entropy. Each bit
saved in this minimum adds one bit of Holevo information. To study
how this entropy drop depends on the order, we use the R\'enyi
entropies, defined for $\alpha\ge0$ by
\[
 S_\alpha(\rho)=\frac{\log(\Tr\rho^\alpha)}{1-\alpha}
 \quad(0<\alpha\ne1),\qquad S_1=S,\qquad S_0(\rho)=\log\rank\rho .
\]
Write $h_\alpha(\ch)=\min_\rho S_\alpha(\ch(\rho))$. At length $k$
additivity means $c_k(\ch)=c_1(\ch)$ for the Holevo information and
$h_\alpha(\ch^{\otimes k})=kh_\alpha(\ch)$ for the minimum output
entropy of order $\alpha$.

Both equalities can first fail at the same prescribed length even
when two successive uses erase all information. In fact, we can make
$\ch\circ\ch$ completely depolarizing, so that every state is sent
to $I_d/d$. Here $I_d$ is the identity in dimension $d$, which we
count as $\ceil{\log d}$ qubits.

The channel can also be mixed-unitary and rational. The first
condition means that $\ch$ is a convex combination of unitary
conjugations. The second means that in fixed bases its unnormalized
Choi matrix $\operatorname{Choi}(\ch)=\sum_{u,v}\ket u\!\langle v|\otimes
\ch(\ket u\!\langle v|)$ has rational real and imaginary parts.
We use superscripts $T$ and $\dagger$ for transpose and adjoint.

Fix positive integers $N,g,\Delta$. We require additivity through $N$
uses and a gain of more than $g$ bits per use by length $N+\Delta$.
For $T$ below, $R$ and $t_*$ are the one-use rate and minimum
output entropy. The comparison channel $T_0$ keeps the rate $R$
at every length.

\begin{theorem}\label{thm:all}
There is an absolute $\delta>0$ with the following property.
For positive integers $N,g,\Delta$, put $n=N+\Delta$.
One can construct two rational mixed-unitary channels $T,T_0$ on the
same $O(gn^2/\Delta)$ qubits and integers $R,t_*$ such that
$c_k(T_0)=R$ for all $k\ge1$ and, simultaneously for $0\le\alpha\le1+\delta$,
\begin{equation}\label{eq:all}
\begin{alignedat}{3}
 c_k(T)&=R, &\qquad h_\alpha(T^{\otimes k})&=kt_* &\qquad &(1\le k\le N),\\
 c_k(T)&>R+g, & h_\alpha(T^{\otimes k})&<k(t_*-g) &&(k\ge n).
\end{alignedat}
\end{equation}
Both $T\circ T$ and $T_0\circ T_0$ are completely depolarizing.
\end{theorem}

With $\Delta=1$ the first violation occurs at $N+1$ uses for the
Holevo information and every R\'enyi order in $[0,1+\delta]$.
This costs $O(gN^2)$ qubits. Allowing a wider window can reduce
the cost to $O_\eta(gN)$ qubits for $\Delta=\ceil{\eta N}$ with
fixed $\eta>0$. For real $g>0$ we can use $\ceil{g}$.

The delay concerns parallel uses. Feeding the output of $T$ back
into $T$ leaves it maximally mixed and independent of any reference
system, so $C(T\circ T)=0$. On traceless matrices $T$ has square zero,
so all its eigenvalues there vanish. Mixing takes just two steps
for every $N$.

The two channels share this mixing time, their dimensions and their
first $N$ rates, yet $C(T)-C(T_0)>g$. Any estimate based on these data
alone must err by more than $g/2$ for at least one channel. Since
the dimensions grow with $N$, the theorem leaves open the following
question. Given the dimensions and a rational $\varepsilon>0$, can
we compute a cutoff $k_0$ such that
$C(\ch)-\max_{1\le k\le k_0}c_k(\ch)\le\varepsilon$ for all channels
of those dimensions?

\bmhead{Earlier work}
Shor~\cite[\href{https://arxiv.org/pdf/quant-ph/0305035\#page=5}{Theorem~1}]{shor}
proved that the universal additivity conjectures for Holevo
information and minimum output von Neumann entropy are equivalent.
Hastings~\cite[\href{https://arxiv.org/pdf/0809.3972\#page=2}{Theorem~1}]{hastings}
disproved the latter. Wang~\cite[\href{https://arxiv.org/pdf/2609.18222v2\#page=5}{Corollary~1.3}]{wangtwo}
and Cheng, Lovitz and Wu~\cite[\href{https://arxiv.org/pdf/2609.26743v2\#page=1}{Theorem~1}]{clw}
constructed sequences of channels with $c_1\to0$ and $c_2\to\infty$.
Here we can choose the delay and a lower bound on the gain
independently, without requiring $c_1$ to be small.

A delayed Holevo gain still requires $c_1>0$. By strict concavity
of entropy, a channel with $c_1=0$ has constant output. In quantum
communication, however, the optimized coherent information can
vanish at one use and become positive later. A Stinespring
isometry embeds the input into the tensor product of the output
and an environment.
Tracing out the environment gives the channel. The optimized coherent
information is the maximum of output entropy minus environment
entropy over all input states.
Cubitt et al.~\cite[\href{https://arxiv.org/pdf/1408.5115\#page=3}{main theorem}]{cubitt} constructed
channels of positive quantum capacity for which this quantity vanishes
through any prescribed blocklength.

For the minimum output entropy, Ruskai~\cite[\href{https://arxiv.org/pdf/0708.1902\#page=16}{Problem~19}]{ruskai}
asked whether additivity can first fail at a higher tensor power
for some positive R\'enyi order. At order zero the same question
concerns multiplicativity of the minimum output rank
$r(\ch)=\min_\rho\rank\ch(\rho)=2^{h_0(\ch)}$.
Cubitt et al.~\cite[\href{https://arxiv.org/pdf/0712.3628}{Theorem~1}]{rankpair}
exhibited a pair of channels violating multiplicativity.
Duan and Shi~\cite[\href{https://arxiv.org/pdf/0712.3700\#page=4}{after Eq.~(7)}]{duanshi}
described a violation for two copies of one channel.

Zhang~\cite[\href{https://yuxuanzhang1995.github.io/assets/pdf/agentic/delayed-onset-additivity.pdf}{Theorem~1
and Propositions~5, 7}]{zhang}
reports a computer-assisted example in which the minimum rank
first fails to multiply at three uses. It is $3$ at one use, $9$
at two and at most $26$ at three. Giving the sender
a choice between this channel and a fixed output state yields a
first violation at three uses for order $1/1000$. Adjusting the
state to the order gives the same conclusion for every sufficiently
small positive order. Taking $N=2$ and $\Delta=1$ in
Theorem~\ref{thm:all} gives a single channel with its first violation
at three uses for every order in $[0,1+\delta]$.

For general $N$, setting $\alpha=0$ in Theorem~\ref{thm:all} gives
\[
 r(T^{\otimes k})=r(T)^k\quad(1\le k\le N),\qquad
 r(T^{\otimes k})<2^{-kg}r(T)^k\quad(k\ge n).
\]
We can read $r(T^{\otimes k})$ as the least nonzero rank in the
$k$th tensor power of a matrix space. Identify each vector
$\sum_{u,v}X_{uv}\ket u\ket v$ in the range of a Stinespring isometry
for $T$ with its matrix $X$ in output and environment bases. A unit
vector gives the output $XX^\dagger$ of rank $\rank X$. Mixing cannot
lower the minimum rank, and $k$ uses give the tensor power of the range.

\bmhead{Proof sketch}
To obtain the rank drop at length $n$, we adapt a pair of channels
constructed by Wang~\wcite{1}{Theorem~1}. Their Holevo information in
one joint use exceeds the sum of their classical capacities. Our channels
$P,Q$ each have a data register and a control register that selects
a phase index. Choosing the same index and maximally entangling the
data registers gives a paired output of small rank.

To delay the gain, we let the sender choose one copy of $P$ or
$n-1$ copies of $Q$ at each use. For $N=3$ and $n=4$, start with
three copies of $Q$. Each use of $P$ then completes one pair.
\begin{center}
\begin{tabular}{@{}l@{\hspace{2.0em}}c@{\hspace{1.7em}}c@{\hspace{1.7em}}c@{\hspace{1.7em}}c@{}}
\toprule
Number of uses & 1 & 2 & 3 & 4\\
\midrule
Pairs formed & 0 & 1 & 2 & 3\\
Copies of $Q$ left unpaired & 3 & 2 & 1 & 0\\
\bottomrule
\end{tabular}
\end{center}
In $N$ uses, choosing the $Q$ branch even once leaves at most
$N-1$ copies of $P$, so at least $(n-1)-(N-1)=\Delta$ copies of $Q$
go unpaired. At length $n$ we can pair all $n-1$ copies.

Pairing gives one output of small rank at length $n$. Ruling out an
earlier gain requires an entropy lower bound for \emph{every} joint
input at length $N$. We add different amounts of randomness to the
two branches so that each unpaired copy of $Q$ helps enforce this
bound. A third branch prepares a fixed state attaining it. Finally,
a label lets the sender rotate the output without changing its entropy.
Using all labels equally often makes the average output maximally
mixed, giving the Holevo gain.

\bmhead{Organization of the paper}
Section~\ref{sec:switch} reduces the theorem to two entropy bounds
on $P,Q$. Section~\ref{sec:all} constructs the pair and gives an
algorithm to compute the qubit count, $R,t_*$ and both Choi matrices
from $N,g,\Delta$. Section~\ref{sec:consequences} bounds the required
entanglement and dimensions. The count in Appendix~\ref{app:moment}
keeps the qubit cost quadratic in $N$ for $\Delta=1$.

\Needspace{9\baselineskip}
\section{Reduction to two entropy bounds}\label{sec:switch}

R\'enyi entropy is nonincreasing in the order. The entropy of a
mixture is at least the smallest component entropy, by support
inclusion at order zero and concavity at order one. For other
positive orders, Jensen's inequality in an eigenbasis of the mixture
gives concavity of $\Tr\rho^\alpha$ below one and convexity above one.
Thus pure inputs suffice for $h_\alpha$.

To turn a drop in minimum output entropy at order one into an
equal Holevo gain, we let the sender choose a label that rotates
the data output without changing its entropy. Averaging over all
labels makes the data maximally mixed. The channel randomizes the
label, so a second application performs this average automatically.

\begin{lemma}[Mixed-unitary extension]\label{lem:switch}
Let $E$ be a rational channel with input dimension $b$ and output
dimension $d_0$. Choose powers of two $D\ge2d_0$ and $f\ge bD$.
There is a rational mixed-unitary channel $T$ of dimension
$D^3 f$ whose square under composition is completely depolarizing and
which satisfies, for every $k\ge1$ and $\alpha\ge0$,
\begin{equation}\label{eq:lift}
 h_\alpha(T^{\otimes k})=h_\alpha(E^{\otimes k})+k\log(D^2 f),
 \qquad \chi(T^{\otimes k})=k\log D-h_1(E^{\otimes k}).
\end{equation}
\end{lemma}
\begin{proof}
We adapt Rosgen's construction~\cite[\href{https://arxiv.org/pdf/0804.1936v2\#page=3}{Sect.~II, Eqs.~(6)--(9)}]{rosgen}
to preserve the minimum output entropy on the data register before
adding the label.

We embed the output of $E$ in the first $d_0$ coordinates of $\mathbb C^D$.
By the Choi rank bound~\cite{choi}, we can realize $E$ by a Stinespring
isometry with environment dimension at most $bd_0\le f$. Identifying
the input with the first $b$ coordinates of $\mathbb C^f\otimes\mathbb C^D$,
we extend the isometry to a unitary on this space.

Averaging over the relative sign of the input subspace and its
complement removes the off-diagonal blocks. We depolarize the
complement by averaging over cyclic shifts and diagonal phases
on it, then apply the unitary and depolarize the environment.
Each operation is mixed-unitary.

The environment factors out in the state $I_f/f$. The data register
carries the output of $E$ on the input subspace and a fixed state
$\gamma$ on its complement. Write $\|\cdot\|_\infty$ for the operator norm.
The unitary sends the complement projector to the identity minus
the range projector of the isometry, so tracing out the environment
gives
\[
 \gamma=\frac{fI_D-E(I_b)}{Df-b},
 \qquad \|\gamma\|_\infty\le\frac{f}{Df-b}\le\frac2D\le\frac1{d_0}.
\]
The inequalities follow in turn from positivity of $E(I_b)$,
$Df\ge2b$ and $D\ge2d_0$. The formula proves rationality for any unitary
extension. Since each eigenvalue of $\gamma$ is at most $1/d_0$, we have
$S_\alpha(\gamma)\ge\log d_0$.

For $k$ uses, each complement output factors from the rest once we
condition on the subspace choices. Replacing it by an independent
output of $E$ cannot increase the entropy since the replacement has
rank at most $d_0$. Mixing over choices cannot lower the minimum,
so the minimum data entropy is $h_\alpha(E^{\otimes k})$, attained
on the original input subspaces.

On one qubit let $X$ exchange the basis vectors and $Z$ change the
sign of the second. The $D^2$ Pauli unitaries on the data are tensor
products of $I_2,X,Z,XZ$. Following Shor~\cite[Sect.~9]{shor} and
Fukuda~\cite[Lemma~6.2]{fukuda}, we apply the Pauli unitary selected by
an input label and then depolarize the label. This removes the
off-diagonal label blocks. The controlled unitary preserves the mixed-unitary
property. Its integer entries preserve rationality.

For fixed labels the data entropy is unchanged, and mixing over
labels cannot lower its minimum. The uniform label and environment
add $\log(D^2f)$ bits per use, giving the first identity
in~\eqref{eq:lift}.

The Holevo information is at most the logarithm of the output
dimension minus the minimum output entropy. To attain this bound,
use a minimizing input for $E^{\otimes k}$ at order one with all
Pauli strings as equiprobable labels. Averaging over these strings
depolarizes the data and proves the second identity. On a
second application the label is already uniform and independent,
so the same average depolarizes the data for every input.
\end{proof}

Fix $N,g,\Delta$ and $n=N+\Delta$ as in Theorem~\ref{thm:all}.
We need entropy bounds at just two blocklengths, $N$ and $n$.
For integers $t\ge0$ let $\tau_t=I_{2^t}/2^t$, including $\tau_0=1$.
Suppose a rational channel $E$ has a one-use output of rank at
most $2^t$ and, for some absolute $\delta>0$, satisfies
\begin{equation}\label{eq:ends}
 h_{1+\delta}(E^{\otimes N})\ge Nt,\qquad
 h_0(E^{\otimes n})\le nt-2gn .
\end{equation}

Both bounds extend to all $\alpha\in[0,1+\delta]$ by monotonicity.
For $k\le N$, append $N-k$ independent copies of the one-use output
to any $k$-use output. Each adds at most $t$ bits, and the first
bound requires at least $Nt$ bits in total. The original output
must therefore have entropy at least $kt$. Repeating the one-use
output attains equality.

For $k\ge n$, write $k=an+r$ with $a\ge1$ and $0\le r<n$.
Use $a$ copies of a minimum-rank $n$-use output and $r$ copies of
the one-use output. The second bound saves at least $2agn$ bits
relative to $kt$. Doubling the target saving in~\eqref{eq:ends}
covers the incomplete block, since $k<(a+1)n\le2an$ gives $2agn>kg$.

Choose an integer $h\ge t$ such that the input and output dimensions
of $E$ are at most $2^h$. We apply Lemma~\ref{lem:switch} to $E$ and
to the channel with one-dimensional input that prepares $\tau_t$.
In both cases we take $D=2^{h+1}$ and $f=2^{2h+1}$. The resulting
channels $T,T_0$ act on $5h+4$ qubits and satisfy~\eqref{eq:all} with $R=h+1-t$ and
$t_*=t+4h+3$. It remains to construct $E$ with $h=O(gn^2/\Delta)$.

We construct $E$ with three branches. Put $L=n-1$. The sender
can choose one copy of $P$ or $L$ copies
of $Q$. We set integer entropy targets $x,y$ for these branches
and add independent random bits to bring both up to $t=\max\{0,x,y\}$.
As in Zhang~\cite[Lemma~2]{zhang}, a third branch prepares a fixed
state of entropy $t$.

The input space of $E$ is the direct sum of a one-dimensional space
and the input spaces of $P$ and $Q^{\otimes L}$. The channel measures
the summand, applies the corresponding map
\[
 1\mapsto\tau_t,\qquad
 \rho\mapsto\tau_{t-x}\otimes P(\rho),\qquad
 \rho\mapsto\tau_{t-y}\otimes Q^{\otimes L}(\rho),
\]
and discards the label. Zero padding embeds the outputs in a common space
where their supports may overlap~\cite[Sect.~2.3]{wangtwo}. For
orthogonal outputs see \cite[Proposition~1]{fw}.

Let $i$ and $j$ count uses of the $P$ and $Q$ branches.
For~\eqref{eq:ends} it suffices to find rational channels $P,Q$
and a state $\omega$ with rational entries on their joint input
such that
\begin{equation}\label{eq:tests}
\begin{aligned}
 h_{1+\delta}(P^{\otimes i}\otimes Q^{\otimes jL})
    &> ix+jy &&(i,j\ge0,\ 1\le i+j\le N),\\
 L S_0\big((P\otimes Q)(\omega)\big)&\le Lx+y-2gn .
\end{aligned}
\end{equation}
We omit zeroth powers. Fix the branch choices at length $N$.
The uniform registers contribute $Nt-ix-jy$ bits. If $i+j>0$,
the first test gives more than $ix+jy$ bits on the remaining
registers even for a joint input. Choosing the fixed state every
time gives exactly $Nt$ bits. Mixing cannot lower this minimum.

At length $n$ choose the $P$ branch $L$ times and the $Q$ branch
once. Feed a copy of $\omega$ into each pair. The uniform registers
contribute $nt-Lx-y$ bits, so the second test saves at least $2gn$
bits. Strictness in the first test and rationality of $\omega$ make
both tests finitely verifiable (Sect.~\ref{sec:rational}).

To meet both tests we use three estimates on the pair $P,Q$.
Fix a prime $p>2^{500}$ and put
\[
 \delta=\frac{1}{16p^5-1},\qquad \ell=\ceil{\log p},\qquad e=10^4\ell^2 .
\]
Here $i,j$ count copies of $P,Q$, so one use
of the $Q$ branch counts as $L$ copies. The parameter $m$ counts
noise coordinates in each copy. For every even $m\ge p^{16}$,
Sect.~\ref{sec:all} gives rational $P,Q,\omega$ and reference
values $U,V$ such that
\begin{align}
 h_{1+\delta}(P^{\otimes i})&\ge i\big(U+m/(2p)\big) &&(i\ge1),\label{pure}\\
 h_2(P^{\otimes i}\otimes Q^{\otimes j})&\ge iU+jV-(i+j)e
                          &&(i,j\ge0,\ i+j>0),\label{mixed}\\
 S_0\big((P\otimes Q)(\omega)\big)&\le U+V+\ell . \label{eq:lowrank}
\end{align}
Both channels use at most $4\ell m$ input and output qubits, and
$0\le U,V\le4\ell m$. The surplus over $U$ in~\eqref{pure} grows
linearly with $m$, whereas the error per factor in~\eqref{mixed}
and the cost of a rational input in~\eqref{eq:lowrank} are independent
of $m$.

\topic{Choosing the padding}
Let $i,j$ again count branch choices. The long test depends on
$x,y$ only through $Lx+y$. Raising $x$ by one bit and lowering
$y$ by $L$ bits leaves this sum unchanged. In a short block with
$j\ge1$, however, the target $ix+jy$ falls by $jL-i$ bits, exactly
the number of copies of $Q$ left unpaired. When $j=0$ the target
rises, but the surplus in~\eqref{pure} gives us room to raise it.

We allow $\ell$ extra bits per pair for the rational input and one
bit per branch to make the short tests strict. Set $g'=g+\ell+1$
and take the even width
\begin{equation}\label{eq:width}
 m=2\left(p^{16}+\left\lfloor\frac{16p(g'+e)n}{\Delta}\right\rfloor+1\right).
\end{equation}
We round the bound per copy in~\eqref{pure} down to $X$ and choose
$Y$ so that $LX+Y\ge L(U+V)+2g'n$. Lowering both targets by one bit gives
\[
 X=\lfloor U+m/(2p)\rfloor,\qquad
 Y=\lceil L(U+V)\rceil-LX+2g'n,\qquad x=X-1,\quad y=Y-1 .
\]
At length $n$ the reductions cost $L+1=n$ bits, leaving a saving
of at least $2g'n-n-L\ell\ge2gn$ by~\eqref{eq:lowrank}.

For short products with $j=0$, the first test follows from~\eqref{pure}
since $x<X$. If $j\ge1$, then $i\le N-1=L-\Delta$, so $jL-i\ge j\Delta$
and $i+jL\le2jL$. Even before reducing the targets we have
\begin{align*}
 iX+jY-h_{1+\delta}(P^{\otimes i}\otimes Q^{\otimes jL})
 &\le -(jL-i)(X-U)+j(2g'n+1)+(i+jL)e\\
 &\le j\left(2g'n+1+2Le-\frac{m\Delta}{4p}\right)<0 .
\end{align*}
The first inequality uses $1+\delta<2$, the order-two
bound~\eqref{mixed} with $jL$ copies of $Q$ and the rounding error
of at most one in $Y$. The second uses the bounds on the branch counts
and $X-U\ge m/(2p)-1\ge m/(4p)$. The last inequality follows from
$m\Delta\ge16p(g'+e)n$ and $L<n$. This proves~\eqref{eq:tests}.

Combining $g'\le m$ from~\eqref{eq:width} with $0\le U,V\le4\ell m$
gives $|x|,|y|\le10\ell mn$ and hence $t,t-x,t-y\le20\ell mn$.
The three input dimensions sum to at most $3\cdot 2^{4\ell mL}$,
and each padded output uses at most $20\ell mn+4\ell mL$ qubits.
Thus $h=32\ell mn=O(gn^2/\Delta)$ suffices by~\eqref{eq:width}.
The implied constant is absolute but impractically large.

\Needspace{9\baselineskip}
\section{The channel pair}\label{sec:all}

The rank bound~\eqref{eq:lowrank} concerns just one input.
Each channel applies random shifts and phase changes (Weyl
displacements) and reports part of the noise. For the paired input
at a fixed phase index, only the difference of the noise vectors
matters. We bound the rank by counting the possible differences
for each report.

The entropy bounds~\eqref{pure} and~\eqref{mixed}, however, must hold
for every input at every length. We choose the displacements so that
we can bound the purity $\Tr\sigma^2$ of any output $\sigma$. This
gives~\eqref{mixed}. For copies of $P$ alone we first prove twice
the surplus in~\eqref{pure} at order one. Section~\ref{sec:interval}
shows how to keep half of it at order $1+\delta$. Both arguments
allow different phase indices on different copies. We use this
freedom in Sect.~\ref{sec:rational} to make the channels rational.

\subsection{Flagged Weyl channels}\label{sec:weyl}

Fix the prime $p$ of Sect.~\ref{sec:switch} and an even width
$m\ge p^{16}$. Write $\F$ for the field of $p$ elements and
$\F^\times$ for its nonzero elements. The data register has dimension
$d=p^{m/2}$, and a noise vector has $m$ coordinates in $\F$.

Let $J$ denote both a nonsingular alternating form on $\F^m$ and its
matrix in the original coordinates. In symplectic coordinates $(s_v,t_v)$ for $v\in\F^m$, we have
$J(v,u)=t_v\cdot s_u-s_v\cdot t_u$. Write
$e_p(a)=\exp(2\pi\mathrm i a/p)$. For each phase index $r\in\F^\times$,
the Weyl displacements act on the basis indexed by $z\in\F^{m/2}$ as
\[
 W^{(r)}_v\ket z=e_p\big(r t_v\cdot(z+s_v/2)\big)\ket{z+s_v},
 \qquad z\in\F^{m/2}.
\]
Here $1/2$ is taken in $\F$. The multiplication law is
$W^{(r)}_v W^{(r)}_u=e_p(rJ(v,u)/2)W^{(r)}_{v+u}$.
These unitaries form an orthogonal matrix basis for the trace inner
product since their adjoints have index $-v$ and their traces vanish
for $v\ne0$.

Only the phases depend on $r$. For a noise vector $y\in\F^m$ we set
\[
 V_y^{(r)}=W^{(r)}_{-(J^T)^{-1}y},\qquad
 (V_y^{(r)})^\dagger W^{(r)}_v V_y^{(r)}=e_p(r y\cdot v)W^{(r)}_v .
\]
The minus sign puts the adjoint on the left in the second identity
(cf.~\wcite{6}{Sect.~S1.2}).

Each channel reports part of the noise in a flag, an output
register with orthogonal states for distinct labels. To count the
support of the paired output, we split Wang's mask
flags~\wcite{6}{Definition S1} into sublabels. The dilation channel
draws noise from an interval of length $q$. We choose the retention
probability $\lambda$ of the mask channel so that both channels
give the same weight to each nonzero Fourier frequency in the
purity calculation. Set
\[
 q=\lfloor\sqrt p\rfloor,\qquad a=p-q,\qquad b=q(q-1),\qquad
 \lambda=\frac{a}{a+b}.
\]

\Needspace{4\baselineskip}
The mask channel $P_r$ retains each coordinate independently with
probability $\lambda$. Given the retained set $M$, it draws $y\in\F^m$
uniformly subject to $y_j=0$ on $M$ and applies $V_y^{(r)}$. The
flag reports $M$ and an independent uniform sublabel given $M$.
With $Z=((a+b)q)^m$, the sublabel count and probability per flag are
\[
 q_M=(ap)^{|M|}(bq)^{m-|M|},\qquad
 \frac{\Pr(M)}{q_M}=Z^{-1}(q/p)^{|M|}.
\]

The dilation channel $Q_r$ reports a uniform vector of nonzero
multipliers $A\in(\F^\times)^m$. Given $A$, it draws each $y_j$
independently and uniformly from $A_j\{0,\ldots,q-1\}$ and applies
$\overline{V_y^{(r)}}$, the entrywise conjugate of $V_y^{(r)}$.
There are $F=(p-1)^m$ possible dilation flags.

We send the maximally entangled state
$\ket{\Phi}=d^{-1/2}\sum_z\ket z\ket z$ through $P_r\otimes Q_r$.
For any matrix $B$ on the data register,
$(I\otimes\overline B)\ket\Phi=(B^\dagger\otimes I)\ket\Phi$.
By the Weyl multiplication law, the resulting data vector depends,
up to phase, only on the difference between the noise vectors.
For fixed flags there are at most $p^{m-|M|}q^{|M|}$ differences.
On a retained coordinate the mask noise vanishes and the dilation
noise takes only $q$ values. Each remaining coordinate admits at most
$p$ differences. Summing over the orthogonal flags gives
\[
 \rank\bigl((P_r\otimes Q_r)(\ket\Phi\!\langle\Phi|)\bigr)
 \le F\sum_M q_M p^{m-|M|}q^{|M|}
 = Fp^m Z .
\]
Substituting $q_M$ gives a contribution of
$apq+bqp=pq(a+b)$ per coordinate.

In each coordinate the Fourier weights are one at zero and $w$
elsewhere. Their squares sum to $H$. Set
\[
 w=\frac{p-q}{q(p-1)},\qquad H=1+(p-1)w^2,\qquad
 a_m=\frac m2\log H .
\]
We divide the logarithm of the rank bound between the channels by setting
\[
 U=\log(dZ)+a_m,\qquad V=\log(dF)-a_m .
\]
Since $d^2=p^m$, the rank bound is $2^{U+V}$. The purity estimate below accounts
for the signs of $a_m$.

For the entropy lower bounds, every nonzero multiple of $J$ must
satisfy Wang's mean-nullity and row bounds~\wcite{8}{Sect.~S1.3}.
The principal submatrix on the random mask $M$ must have expected
nullity at most $\sqrt m$. After elimination of a nonsingular
principal block, the row bound~\wcite{8}{Lemma S4} limits how many
inputs the specified submatrices can map to vectors of high
probability under a product law.

For a vector $v$ let $\wt(v)$ count its nonzero coordinates.
To control the purity we require each nonzero multiple of $J$
with Weyl basis $W_v$ to satisfy
\begin{equation}\label{norm}
 \left\|\sum_{v\in\F^m} w^{\wt(v)} W_v\otimes W_{-v}
 \right\|_\infty\le2^{a_m+e},
\end{equation}
where the operator norm is independent of the choice of Weyl basis
for the form (Appendix~\ref{app:moment}).

Choose the entries above the diagonal independently and uniformly.
Since $\ln p>336$, the probability of singularity or failure of
one of Wang's tests is at most $p/(p^2-1)+3/m$~\wcite{8}{Sect.~S1.3}.
Lemma~\ref{moment} bounds the probability that $J$ is nonsingular
and fails~\eqref{norm} by $p^{-m}$. Each nonzero multiple of $J$
has the same law, so the probability of any failure is at most
\[
 (p-1)\left(\frac{p}{p^2-1}+\frac3m+p^{-m}\right)<1
\]
since $3/m+p^{-m}\le4/m<1/(p^2-1)$. We fix a form passing all tests.

\topic{Mixed products}
In a product of $i$ mask channels and $j$ dilation channels we
allow a different nonzero phase index for each factor. For index
$r$ we use the Fourier bases
\[
 W^{(r)}_{v/r}\quad\text{on a mask input},\qquad
 \overline{W^{(r)}_{-v/r}}\quad\text{on a dilation input}.
\]
These bases correspond to the forms $r^{-1}J$ and $-r^{-1}J$,
since scaling both arguments contributes $r^{-2}$ and conjugation
reverses the phase. In either basis, conjugating by the noise operator
with its adjoint on the left gives the same factor $e_p(y\cdot v)$.

For $v\in\F^{m(i+j)}$, let $W_v^{\rm prod}$ be the tensor product
of these basis elements on successive blocks of $m$ coordinates.
The joint input state $\rho$ has Fourier coefficients
$\widehat\rho(v)=\Tr(\rho W_v^{\rm prod})$.
The purity of the output $\sigma$, including the flags, is
\begin{equation}\label{purity}
 \Tr\sigma^2=
 (dZ)^{-i}2^{-2i a_m}(dF)^{-j}
 \sum_v w^{\wt(v)}|\widehat\rho(v)|^2 .
\end{equation}

For fixed flags, Weyl orthogonality gives the conditional data
purity as the sum of squared Fourier coefficients divided by $d^{i+j}$.
The output is block diagonal in the flags, so each conditional
purity enters with the square of its flag probability.

For a mask, only coefficients supported on $M$ survive the average
over the noise. Summing the squared flag
probabilities over the $q_M$ sublabels gives
$\Pr(M)^2/q_M=Z^{-1}\Pr(M)(q/p)^{|M|}$. To sum over masks we use
the two identities
\[
 1-\lambda+\lambda q/p=\frac{1}{H},\qquad
 \frac{\lambda q/p}{1-\lambda+\lambda q/p}=w ,
\]
which follow from $bp+aq=q^2(p-1)$ and
$p(a+b)=q^2(p-1)+(p-q)^2$. The first identity gives the total weight
$Z^{-1}H^{-m}=Z^{-1}2^{-2a_m}$. By the second, the normalized law
retains each coordinate independently with probability $w$.

The dilation flags are uniform, so their squared probabilities
sum to $F^{-1}$. A random multiplier fixes the zero frequency
and sends each nonzero frequency to a uniform nonzero one. By Parseval the squared Fourier coefficients of the
uniform interval law sum to $p/q$, with one unit at zero. Their
mean away from zero is $(p/q-1)/(p-1)=w$. Multiplying over coordinates
gives~\eqref{purity} (cf.~Wang~\wcite{9}{Proposition S5}).

The basis element at $-v$ is the adjoint of the one at $v$.
Thus the sum in~\eqref{purity} is the expectation in $\rho\otimes\rho$
of a tensor product of the operators in~\eqref{norm}, up to a
reordering of the factors. Since their norms multiply, the sum is
at most $2^{(i+j)(a_m+e)}$ even for entangled inputs. Taking the
negative logarithm in~\eqref{purity} gives
\[
\begin{aligned}
 S_2(\sigma)
 &\ge i\log(dZ)+2ia_m+j\log(dF)-(i+j)(a_m+e)\\
 &=iU+jV-(i+j)e .
\end{aligned}
\]
This proves~\eqref{mixed} for every choice of phase indices.

\topic{Mask products}
With $j=0$,~\eqref{mixed} gives only $i(U-e)$. To beat $iU$,
we reinterpret the sum in~\eqref{purity}, bounded by $2^{i(a_m+e)}$.
Retaining coordinates independently with probability $w$ keeps the
coefficient at $v$ with probability $w^{\wt(v)}$. This verifies the moment
hypothesis of Wang~\wcite{19}{Lemma S17}, with reference rate $a_m/m$
and excess $e/m$ bits per coordinate. The lemma permits different
forms and its width threshold is at most $p^2+1\le m$~\wcite{20}{Sect.~S4.3}.

With $s_p=1/[\sqrt p\,(10^6\ln p)^8]$, the lemma bounds the mean
entropy deficit per coordinate by $\lambda\log(p/q)-a_m/m+e/m-s_p$.
Subtracting $im$ times this bound from $i\log d$ shows that the mean
data entropy conditioned on the masks is at least
\[
 i\left[\log d-m\lambda\log(p/q)+a_m+ms_p-e\right].
\]
Each mask flag has log probability $-\log Z-|M|\log(p/q)$.
Since $\E|M|=m\lambda$, adding the flag entropy
$i[\log Z+m\lambda\log(p/q)]$ cancels the term in $\lambda$.
Using $s_p\ge2/p$~\wcite{20}{Sect.~S4.3} and $e\le m/p$ from
$m\ge p^{16}$ gives
\begin{equation}\label{eq:margin}
 S(\sigma)\ge i(U+ms_p-e)\ge i(U+m/p).
\end{equation}

\subsection{A uniform interval above one}\label{sec:interval}

For a fixed number $i$ of mask channels, continuity and compactness
preserve half the surplus in~\eqref{eq:margin} near order one.
The interval could shrink with $i$. To get a uniform interval it
suffices to lose at most $1/(2p)$ bits per coordinate. Since the
bound holds for every output, we can compare the R\'enyi entropy
of one output with the von Neumann entropy of another.

Write $\|Y\|_r$ for the Schatten $r$-norm, the $\ell_r$ norm of the
singular values of $Y$. We use the Hilbert--Schmidt inner product
$\langle X,Y\rangle=\Tr(X^\dagger Y)$ and call $Y$ an amplitude of
$YY^\dagger$ if $\|Y\|_2=1$. The lemma bounds the loss per projection.
We will use one projection for each of the $im$ coordinates.

\begin{lemma}\label{interpolation}
Let $\Pi_1,\ldots,\Pi_s$ be orthogonal projections on the full
space of complex matrices of a fixed rectangular size. Suppose each
fixes a subspace $\mathcal S$ pointwise and their ordered product
$\Pi$ maps into
$\mathcal S$. If $\|\Pi_j X\|_\infty\le B\|X\|_\infty$ for all $j,X$,
put $K=1+2B$. For $0<\xi<1$ and $\beta=1/(1-\xi)$, every amplitude
$Y\in\mathcal S$ admits an amplitude $Y'\in\mathcal S$ such that
\[
 S(Y'(Y')^\dagger)-S_\beta(YY^\dagger)\le\frac{2s\xi K}{\ln 2}.
\]
\end{lemma}
\begin{proof}
We construct $Y'$ by projecting an analytic family of matrices
at $z=\xi$ in the strip $0\le\Re z\le1$. Write
$Y=\sum_j\sqrt{\lambda_j}u_jv_j^\dagger$, omitting zero singular
values throughout. To relate the norm after projection to
$S_\beta(YY^\dagger)$, set
\[
 M_\beta=\sum_j\lambda_j^\beta,\qquad
 \pi_j=\lambda_j^\beta/M_\beta,\qquad
 X(z)=\sum_j\pi_j^{(1+z)/2}u_jv_j^\dagger .
\]
Each projection is self-adjoint and fixes $Y$, so $\Pi^\dagger Y=Y$.
By Cauchy--Schwarz and $1+\beta(1+\xi)=2\beta$,
\[
 c:=\|\Pi X(\xi)\|_2
 \ge |\langle Y,\Pi X(\xi)\rangle|
 =\sum_j\sqrt{\lambda_j}\,\pi_j^{(1+\xi)/2}
 =M_\beta^{(1-\xi)/2}>0 .
\]
Normalizing gives $Y'\in\mathcal S$. Interchanging its left and
right singular vectors gives the second family
\[
 Y'=\Pi X(\xi)/c=\sum_k\sqrt{\mu_k}\,a_k b_k^\dagger,\qquad
 D(z)=\sum_k\mu_k^{(1-z)/2}b_k a_k^\dagger .
\]

For each projection we need an analytic family that is unitary
on the left boundary and equals the projection at $z=\xi$.
With $R_j=2\Pi_j-I$ put
\[
 \mathcal A(z)=\prod_{j=1}^s\frac{zI+\xi R_j}{z+\xi},\qquad
 f(z)=\Tr\big[D(z)\mathcal A(z)(X(z))\big],
\]
with the factors in the order of $\Pi$. Each factor is bounded and
continuous on the strip and holomorphic in its interior. The same
holds for $f$ since the trace pairing is bilinear.

On $\Re z=0$ the $j$th factor of $\mathcal A(z)$ acts by $1$ on
the range of $\Pi_j$ and by $(z-\xi)/(z+\xi)$ on its kernel. Both
scalars have modulus one, so the product is unitary for the
Hilbert--Schmidt inner product. As $X(z)$ and $D(z)$ each have
Hilbert--Schmidt norm one, Cauchy--Schwarz gives $|f(z)|\le1$.

On $\Re z=1$ we have $\|X(z)\|_1=\|D(z)\|_\infty=1$.
Self-adjointness and trace duality give $\|\Pi_j X\|_1\le B\|X\|_1$,
hence $\|R_j X\|_1\le K\|X\|_1$. Since $|z+\xi|\ge|z|\ge1$,
each factor multiplies the trace norm by at most
$1+\xi K$, giving $|f(z)|\le(1+\xi K)^s$.

At $z=\xi$ the $j$th factor is $\Pi_j$, so $\mathcal A(\xi)=\Pi$.
Hadamard's three-lines theorem~\cite[\href{https://arxiv.org/pdf/1306.5920v6\#page=5}{Theorem~1}]{beigi}
assigns weight $\xi$ to the right boundary. The logarithmic loss
is thus quadratic in $\xi$. By the bound on $c$ and $1+u\le e^u$,
\[
 M_\beta^{(1-\xi)/2}\sum_k\mu_k^{1-\xi/2}
 \le f(\xi)=c\sum_k\mu_k^{1-\xi/2}
 \le(1+\xi K)^{s\xi}\le\exp(s\xi^2K).
\]
The binary logarithm of the left side is
$\tfrac\xi2[S_{1-\xi/2}(Y'(Y')^\dagger)-S_\beta(YY^\dagger)]$.
Dividing by $\xi/2$ and using $S_{1-\xi/2}\ge S$ gives the claim.
\end{proof}

We now apply Lemma~\ref{interpolation} to the mask channels.
Let $\mathcal P$ be a product of $i$ mask channels with arbitrary
nonzero phase indices. We call the $s=im$ coordinates sites. At each
site a sample $u$ specifies the retention bit, the sublabel and
the noise symbol. A retained site has $ap$ sublabels and zero noise.
An omitted site has $bq$ sublabels and uniform noise in $\F$.
Write $\nu$ for the law of $u$ and $\phi(u)$ for the reported bit
and sublabel.

For a sample string $k=(k_1,\ldots,k_s)$ let $U_k$ be the tensor
product of displacements on the $i$ blocks of $m$ sites. For an input
$AA^\dagger$ with $A$ square, index block rows by reported strings
$l$ and block columns by $k$. With $\mathbf 1$ denoting an indicator, set
\[
 Y_{l,k}=\left(\prod_{j=1}^s
  \mathbf 1_{l_j=\phi(k_j)}\sqrt{\nu(k_j)}\right) U_k A .
\]
Summing over $k$ gives $YY^\dagger=\mathcal P(AA^\dagger)$.
Allowing arbitrary $A$ gives a subspace $\mathcal S$. Since
$\|Y\|_2=\|A\|_2$, every unit vector in $\mathcal S$ is an output amplitude.

To construct the projections, undo $U_k$ by multiplying each
block in column $k$ on the left by $U_k^\dagger$. This
Hilbert--Schmidt isometry turns each
$Y\in\mathcal S$ into a product of site vectors times a common
matrix $A$. In these coordinates we project the pair $(l_j,k_j)$ onto the unit vector
with entries $\mathbf 1_{l_j=\phi(k_j)}\sqrt{\nu(k_j)}$, leaving
the other indices fixed. Conjugating back gives $\Pi_j$. Each
projection fixes $\mathcal S$, and their product imposes the
displayed formula for $Y$ at every site. Its range is therefore
$\mathcal S$.

To bound $\|\Pi_j X\|_\infty$, expand over sample pairs. Write
$k[j\gets u]$ for $k$ with sample $u$ at site $j$. Replacing $v$
by $u$ has coefficient $\sqrt{\nu(u)\nu(v)}$. The noise strings
agree off site $j$, so the Weyl multiplication law gives a displacement
$D_{j,u,v}$ and a phase angle $\theta(k)$ such that
\[
 U_{k[j\gets u]}U_{k[j\gets v]}^\dagger
  = e^{\mathrm i\theta(k)}D_{j,u,v},
\]
where only the phase can depend on the other samples.
The row map applies $D_{j,u,v}$ and changes $\phi(v)$ to $\phi(u)$.
The column map applies the phase and changes $v$ to $u$. Both maps
are partial isometries, so each term has norm at most its coefficient
times $\|X\|_\infty$. Summing gives
\[
 \|\Pi_j X\|_\infty\le
 \left(\sum_u\sqrt{\nu(u)}\right)^2\|X\|_\infty
 \le (ap+pbq)\|X\|_\infty\le p^4\|X\|_\infty .
\]
The second inequality uses Cauchy--Schwarz over the $ap+pbq$ samples,
and the last uses $a,b,q\le p$.

Take $\xi=1/(16p^5)$, so $\beta=1+\delta$. Apply Lemma~\ref{interpolation}
with $B=p^4$ to an amplitude minimizing the order-$\beta$ output
entropy. Since $Y'$ is also an output amplitude of $\mathcal P$,
we have $S(Y'(Y')^\dagger)\ge h_1(\mathcal P)$. Thus
\[
 h_1(\mathcal P)-h_{1+\delta}(\mathcal P)
 \le\frac{2im\xi(1+2p^4)}{\ln 2}\le\frac{im}{2p},
\]
where $2+p^{-4}\le4\ln 2$. This retains at least half the surplus
in~\eqref{eq:margin}, proving~\eqref{pure} for every product of the
flagged masks.

\Needspace{8\baselineskip}
\subsection{Rational channels and effective construction}\label{sec:rational}

Rounding the Choi entries could increase the rank of the paired
output. We make the entries rational by giving the sender a
control register that selects the phase index $r$.

For either family $X_r=P_r$ or $X_r=Q_r$, measure the $p$-dimensional
control in the Fourier basis
$f_r=p^{-1/2}\sum_{z\in\F}e_p(rz)\ket z$, $r\in\F$. If the outcome
is zero, draw a nonzero label uniformly. In either case apply $X_r$
to the data for the resulting label $r$ and discard the label.
The Choi matrix of this channel is
\[
 \sum_{r\ne0}
 \left(f_rf_r^\dagger+\frac{f_0f_0^\dagger}{p-1}\right)^T
 \otimes\operatorname{Choi}(X_r).
\]
The shifts and the sampling probabilities are independent of $r$.
Thus each entry of $\operatorname{Choi}(X_r)$ is a linear combination
of $e_p(ru)$, $u\in\F$, with rational coefficients independent of
$r$. Multiplication by an entry of either transposed Fourier projector
preserves this form, so rationality follows from the character sum
\[
 \sum_{r\ne0}e_p(ru)=p\,\mathbf 1_{u=0}-1 .
\]

Call the resulting channels $P,Q$. Conditioning on the labels
leaves a joint state on the data registers. The bounds~\eqref{pure}
and~\eqref{mixed} hold for each conditional output and hence for
their mixture by Sect.~\ref{sec:switch}.

To prepare $\omega$, put $\ket\Phi$ on the data registers, draw
a single uniform $r\ne0$ and put $f_r$ on both controls. The data
projector $\ket\Phi\!\langle\Phi|$ has rational entries, and averaging
the control projectors gives rational entries by the same character
sum. Hence $\omega$ is rational. Each of the $p-1$ conditional outputs
has rank at most $2^{U+V}$, so their mixture has rank at most
$(p-1)2^{U+V}$. Taking logarithms and using $\log(p-1)\le\ell$
proves~\eqref{eq:lowrank}.

Including the control gives both channels input dimension $pd$.
Their output dimensions are $d(ap+bq)^m$ and $dF$, respectively.
The inequalities $ap+bq\le p^2$, $Z\le p^{3m}$ and $1\le H\le p$
give the bounds on the dimensions and on $U,V$ used in
Sect.~\ref{sec:switch}.

We need not find the alternating form used in the proof. We can
search directly for $P,Q,\omega$ and integers $x,y$ by enumerating
them together with finite certificates for~\eqref{eq:tests}. The
character sum lets us restrict both Choi matrices and the state
to real rational entries. We require the direct sum of the inputs
and each padded output to fit in $h=32\ell mn$ qubits.

We check that tracing out the output of each Choi matrix gives the
identity and that $\Tr\omega=1$. A certificate of positivity for
each matrix is a sum of outer products of rational vectors with
positive rational weights. Elimination at positive diagonal pivots
gives such a decomposition. For the rank bound the certificate
is a factorization of $(P\otimes Q)(\omega)$ through dimension
$r_0$ with $r_0^L\le2^{Lx+y-2gn}$. Row reduction gives rational
factors with $r_0$ equal to the rank.

One input suffices for the rank test. The entropy bound, however,
must hold for every input. The strict inequality lets us check
a finite grid. For each short product let
$\ch=P^{\otimes i}\otimes Q^{\otimes jL}$, $u=ix+jy$ and
$s=1/\delta=16p^5-1$. Let $A,B$ range over square complex matrices
on the input and output, respectively, with real and imaginary parts
of all entries in $[-1,1]$. Put $\rho=AA^\dagger$ and $Y=BB^\dagger$.
Then $h_{1+\delta}(\ch)>u$ holds if and only if
\[
 \max\left\{
   (\Tr\rho-1)^2+\|Y^s-\ch(\rho)\|_2^2,\quad
   2^{-u}-(\Tr Y^{s+1})^s
 \right\}>0
\]
throughout this cube. The first polynomial vanishes precisely
when $\rho$ is a state and $Y$ is the positive
semidefinite $s$th root of its output. Every such pair occurs in
the cube, since both matrices have operator norm at most one and
we can take their positive square roots for $A,B$. On this zero
set the second polynomial is positive precisely when
$S_{1+\delta}(\ch(\rho))=-s\log\Tr Y^{s+1}>u$.

Both polynomials have rational coefficients. Summing the absolute
values of the coefficients of all their first partial derivatives
gives a Lipschitz bound $B_0$ for their maximum in the sup norm.
A uniform rational grid of mesh $\varepsilon$ certifies positivity
if the maximum exceeds $B_0\varepsilon$ at every grid point. Indeed,
every point lies within $\varepsilon$ of a grid point. Conversely,
if the maximum is positive throughout the cube, compactness gives
a positive minimum, so every sufficiently fine grid works.

The pair just constructed passes~\eqref{eq:tests} for the targets of
Sect.~\ref{sec:switch}, so the joint search for data and certificates
terminates. The padding and Lemma~\ref{lem:switch} give the qubit
count, $R,t_*$ and both Choi matrices by rational arithmetic.
The endpoint bounds~\eqref{eq:ends} and the extension identities
\eqref{eq:lift} give~\eqref{eq:all}, proving Theorem~\ref{thm:all}.\qed

Using Wang's bound~\wcite{19}{Eq.~(S34)} in place of
Appendix~\ref{app:moment} gives $e=4\ceil{\sqrt m}\ell$. At most
a fraction $8/\sqrt m$ of nonsingular forms fail a
test~\wcite{20}{Sect.~S4.3}, so the union bound still applies.
We replace~\eqref{eq:width} by the conditions that $m\ge p^{16}$
be even and $m\Delta\ge16p(g'+e)n$. A width of order
$(n/\Delta)^2+gn/\Delta$ suffices. For $\Delta=1$ this gives
$O(N^3+gN^2)$ qubits.

\section{Consequences}\label{sec:consequences}

Let $\ch$ be any channel with $c_j(\ch)=R$ for $1\le j\le N$.
How much entanglement does a sender need to beat $R$ at length $n>N$?

Partition the $n$ inputs into ordered, nonempty blocks
$A_1,\ldots,A_s$ of size at most $N$. For a pure signal $\psi$ let
$\psi_A$ denote its reduced state on $A$ and set
\[
 E_N(\psi)=\min_{(A_1,\ldots,A_s)}\ \sum_{j=1}^{s-1} S(\psi_{A_j}).
\]
Each term measures the entanglement of one block with the rest.
We can omit the last block because its rate is already bounded
by $R$. Each signal can have its own minimizing partition. For a
mixed signal we take the infimum of the average of $E_N$ over all
pure-state decompositions.

\begin{proposition}\label{prop:cost}
If an ensemble $\{p_x,\rho_x\}$ at length $n$ has Holevo information
$\chi_{\rm ens}$, then
\begin{equation}\label{eq:cost}
 \chi_{\rm ens}-nR\le\sum_xp_x E_N(\rho_x).
\end{equation}
\end{proposition}
\begin{proof}
We use a single reference state for all signals and all partitions.
Let $\sigma$ be the average output of an optimal one-use ensemble.
For a state $\omega$ on $j$ outputs, $j\ge1$, write
$D_j(\omega)=\Tr\omega(\log\omega-\log\sigma^{\otimes j})$
for its relative entropy in bits with respect to $\sigma^{\otimes j}$.
This quantity is infinite unless the support of $\omega$ lies in
that of the reference state. For $j\le N$ the product ensemble
with average output $\sigma^{\otimes j}$ attains $jR$ and hence
is optimal. The maximal distance property of Schumacher and
Westmoreland~\cite[\href{https://arxiv.org/pdf/quant-ph/9912122\#page=8}{Eq.~(17) in the preprint}]{optimal}
gives $D_j(\omega)\le jR$ for every $j$-use output with $j\le N$. In
particular, each one-site output marginal is supported on the range
of $\sigma$, so the relative entropy of an output is finite at
every length.

Given an input $\rho$ on $r$ uses, separate a block $A$ of $k\le N$
inputs with $k<r$. Denote its Stinespring output and environment
by $B$ and $F$, the remaining output by $B'$ and the joint state
by $\omega$. Write $S(B)$ for $S(\omega_B)$ and likewise for the
other subsystems. The reference term for this block satisfies
\[
 -\Tr(\omega_B\log\sigma^{\otimes k})\le kR+S(F).
\]
For a pure input on $A$ this follows from $D_k(\omega_B)\le kR$
and $S(B)=S(F)$. If $\rho_A$ is mixed, we average over a pure-state
decomposition. The left side is linear in the input and the entropy
of $F$ is concave, so the inequality still holds.

When we subtract the relative entropy of the remaining output, the
reference terms on $B'$ cancel. We obtain
\begin{align*}
 D_r(\omega_{BB'})-D_{r-k}(\omega_{B'})
 &= -\Tr(\omega_B\log\sigma^{\otimes k})+S(B')-S(BB')\\
 &\le kR+S(F)+S(B')-S(BB')\\
 &\le kR+S(BF)=kR+S(\rho_A).
\end{align*}
For the last inequality we use strong subadditivity~\cite{ssa} in
the weak monotonicity form $S(F)+S(B')\le S(BF)+S(BB')$.
The last equality holds because the isometry on $A$ preserves entropy.

Starting with a pure signal $\psi$, we remove all but the last
block in order. The estimate applies at each step even though the
remaining input may be mixed. The relative entropies telescope,
and the maximal distance bound on the last block gives
\[
 D_n\big(\ch^{\otimes n}(\psi)\big)
 \le nR+\sum_{j=1}^{s-1}S(\psi_{A_j}).
\]
The left side is independent of the partition, so we can minimize
the right side separately for each $\psi$. For a mixed signal
$\rho$, convexity of relative entropy in its first argument gives
the corresponding bound for every pure-state decomposition. Taking
the infimum gives $D_n(\ch^{\otimes n}(\rho))\le nR+E_N(\rho)$.

For $\omega_x=\ch^{\otimes n}(\rho_x)$ the reference terms cancel
on expanding the relative entropies. Nonnegativity of the
relative entropy of the average output then gives
\[
 \chi_{\rm ens}=\sum_xp_xD_n(\omega_x)-D_n\!\left(\sum_xp_x\omega_x\right)
 \le nR+\sum_xp_x E_N(\rho_x).\qedhere
\]
\end{proof}

For $N<n\le2N$, splitting the inputs into two blocks gives
$E_N(\psi)\le\min_{n-N\le |A|\le N}S(\psi_A)$. At $n=N+1$ every
nontrivial cut is allowed. The first block of any partition contributes
at least this minimum, so equality holds.

A mixture of pure states that factor across possibly different
cuts therefore has $E_N=0$. By Proposition~\ref{prop:cost}, no
ensemble of such signals can beat $R$. If a pure-state ensemble
exceeds $R+g$ bits per use at length $N+1$, some signal must have
more than $(N+1)g$ bits of entanglement across \emph{every} nontrivial cut.

The gain also puts a lower bound on the channel dimensions.
Retain the hypothesis $c_j(\ch)=R$ for $1\le j\le N$.
Let $d_{\rm in},d_{\rm out}$ be the input and output dimensions of
$\ch$. If $c_n(\ch)>R+g$ at $n=N+\Delta$, then
\begin{equation}\label{eq:lower}
 \log d_{\rm in}>\frac{ng}{\Delta},\qquad
 2\log d_{\rm out}>R+\frac{ng}{\Delta}.
\end{equation}

For the input bound, partition the inputs into $\Delta$ singletons
and a final block of size $N$. Each singleton contributes at most
$\log d_{\rm in}$ to the sum in~\eqref{eq:cost}, so
\[
 n(R+g)<\chi(\ch^{\otimes n})\le nR+\Delta\log d_{\rm in}.
\]
For the output bound, discard the last $\Delta$ outputs.
Subadditivity and the Araki--Lieb inequality~\cite{araki} bound the
change in the entropy of each output and of the average output by
$\Delta\log d_{\rm out}$. The reduced ensemble can be produced in
$N$ uses, so
\[
 n(R+g)<\chi(\ch^{\otimes n})\le NR+2\Delta\log d_{\rm out}.
\]
Subtracting $NR$ and using $n-N=\Delta$ gives the second inequality
in~\eqref{eq:lower}.

For $\Delta=1$ the input alone requires more than $(N+1)g$ qubits.
Can we reduce the $O(gN^2)$ cost to $O(gN)$ qubits while retaining
all the conclusions of Theorem~\ref{thm:all}?

\appendix
\section{A uniform bound on the doubled Weyl sum}\label{app:moment}

We refine Wang's count~\wcite{7}{Lemma S3} to keep the error
in~\eqref{norm} independent of $m$. We use the notation of
Sect.~\ref{sec:weyl} and extend the row spaces in the trace expansion
to maximal ones. For each maximal space of large weight, a low-rank
correction to a basis matrix pairs off the columns. Call the earlier
column in a pair its opening and the later one its closing. We avoid
a factorial by recovering the pairing from the openings and three matrices.

\begin{lemma}\label{moment}
Take $e=10^4\ell^2$. For a uniform alternating form $J$ on $\F^m$,
$m\ge p^{16}$ even, the probability that $J$ is nonsingular and
fails~\eqref{norm} is at most $p^{-m}$.
\end{lemma}
\begin{proof}
Set $\kappa=\lfloor m/(5000\ell)\rfloor+1$. We group terms of the
trace moment of order $2\kappa$ by row space. The size $t$ of two
minors on disjoint columns controls both the weight of a space
and the number of spaces we must count.

\topic{The trace expansion}
Write $B_J$ for the operator in~\eqref{norm} when $J$ is nonsingular.
To average over all forms, we use the unitaries on $\mathbb C^{p^m}$
defined by $U_v\ket z=e_p(J(v,z))\ket{z+v}$ for $v,z\in\F^m$.
Even for singular $J$ these shifts satisfy
\[
 U_vU_y=e_p(J(v,y))U_{v+y},\qquad U_v^\dagger=U_{-v},\qquad
 \Tr U_v=p^m\mathbf 1_{v=0},
\]
where $\mathbf 1$ denotes an indicator. The adjoint identity makes
$\widetilde B_J=\sum_v w^{\wt(v)}U_v$ Hermitian. For nonsingular
$J$ the doubled Weyl operators $W_v\otimes W_{-v}$ satisfy the same
identities. Thus $B_J$ is also Hermitian with the same spectrum,
since all product traces agree. In particular,
\[
 \|B_J\|_\infty^{2\kappa}\le\Tr B_J^{2\kappa}
 =\Tr\widetilde B_J^{2\kappa}.
\]
For singular $J$ the last trace remains nonnegative since $2\kappa$ is even.

A term indexed by the matrix $[v_1\ \cdots\ v_{2\kappa}]$ with rows
$x_1,\ldots,x_m$ has zero trace unless $\sum_i v_i=0$, so every
contributing row has sum zero. The weight factors over the rows as
$\prod_a w^{\wt(x_a)}$. In the phase $e_p(\sum_{i<j}J(v_i,v_j))$,
the coefficient of $J_{ab}$ for $a<b$ is $\Lambda(x_a,x_b)$, where
\[
 \Lambda(x,y)=\sum_{i<j}(x_i y_j-x_j y_i).
\]
By character orthogonality, averaging over the independent entries
above the diagonal leaves exactly the terms with all coefficients
zero. Their row spaces are isotropic, meaning that $\Lambda$ vanishes
on every pair of vectors in the space.

It suffices to count spaces of dimension $\kappa$.
Let the rows of $G$ form a basis of a surviving space of dimension $r$.
Adding the all-ones matrix to the matrix of $\Lambda$ gives a unit
upper triangular matrix $\Lambda_+$. Isotropy and the zero row sums give
$G\Lambda_+G^T=0$.

Reading the columns of $G$ from left to right, we mark a pivot
whenever the span increases. Right multiplication by $\Lambda_+$
preserves every initial column span, hence the pivot positions.
The pivot columns contribute a product of two invertible $r\times r$
matrices to $(G\Lambda_+)G^T$. The remaining columns must cancel
this rank-$r$ matrix, so they too span $\F^r$. Thus $2\kappa-r\ge r$,
or $r\le\kappa$.

If $r<\kappa$, the orthogonal complement under $\Lambda$ within
the zero-sum hyperplane has dimension at least $2\kappa-1-r>r$.
We can adjoin a vector in this complement outside the row space.
Since $\Lambda$ is alternating, isotropy persists and we can continue
to dimension $\kappa$. Summing over all such spaces $\mathcal V$
counts each surviving matrix at least once. The weights are nonnegative
and the $m$ rows can be chosen independently in each space, so
\[
 p^{-m}\E_J\Tr\widetilde B_J^{2\kappa}\le\sum_{\mathcal V} W(\mathcal V)^m,
 \qquad W(\mathcal V)=\sum_{v\in\mathcal V}w^{\wt(v)} .
\]

For each $\mathcal V$ we normalize the pivot columns of the basis
matrix $G$ to the identity. The other $\kappa$ columns form a second
basis, so $G=[I,A^T]$ for some invertible $A$. We group the columns
only for display and keep their original order when evaluating
$\Lambda$. In grouped coordinates the vectors of $\mathcal V$
are $(x,Ax)$ for $x\in\F^\kappa$.

\topic{Weight loss from two minors}
Let $t$ be the largest integer, possibly zero, for which disjoint
column sets $B,D$ give invertible minors on the same $t$ rows of $A$.
Fix such minors. Disjointness gives independence in the weight estimate,
and maximality limits the count.

Let $\mathsf X\in\F^\kappa$ have independent coordinates with common
law $\mu(z)=w^{2\mathbf 1_{z\ne0}}/H$. The bounds $1.99\le H\le2.02$
follow from $\sqrt p-1\le q\le\sqrt p$. Hence $\mu(0)\ge0.49$ and
$\sum_z\mu(z)^2=[1+(H-1)^2/(p-1)]/H^2\le0.27$.

Write $Z_0(y)$ for the number of zeros at the selected row indices.
We apply Cauchy--Schwarz with weights $2^{\pm Z_0(Ax)/2}$, changing
variables from $x$ to $Ax$ in the factor with negative exponent.
Since $A$ is invertible, this gives
\[
 \frac{W(\mathcal V)}{H^\kappa}
 =\sum_x\sqrt{\Pr(\mathsf X=x)\Pr(\mathsf X=Ax)}
 \le\left(\E 2^{-Z_0(\mathsf X)}\,\E 2^{Z_0(A\mathsf X)}\right)^{1/2}.
\]
The first expectation is $(1-\mu(0)/2)^t\le0.755^t$ by independence.
For the second, restrict both submatrices to any $j$ of the selected
rows. Each restriction has rank $j$, so we can choose $j$ independent
columns in each. Conditional on all other coordinates of $\mathsf X$,
the $j$ outputs are a constant plus two independent invertible images
of $\mu^{\otimes j}$. Both laws are permutations of $\mu^{\otimes j}$,
so Cauchy--Schwarz bounds the probability that all these outputs
vanish by $(\sum_z\mu(z)^2)^j\le0.27^j$.
Each selected row contributes one plus its zero indicator to the
product $2^{Z_0(A\mathsf X)}$. Expanding the product gives $\E 2^{Z_0(A\mathsf X)}\le(1+0.27)^t=1.27^t$.
Combining the two bounds yields
\[
 W(\mathcal V)\le H^\kappa(0.755\cdot1.27)^{t/2}\le H^\kappa(49/50)^t.
\]

\Needspace{6\baselineskip}
\topic{Counting the spaces}
Let $L_0$ be the span of the selected rows and the coordinate vectors
indexed by $B\cup D$. Its dimension $d_{L_0}$ is at most $3t$.
Modulo $L_0$ every row is a multiple of a coordinate vector.

Suppose some row violates this claim. We use the selected rows to clear
its entries on $B$ and, separately, on $D$. Both residuals represent
the original class modulo $L_0$, so each has at least two nonzero
entries outside $B\cup D$. Choose distinct such positions, one per
residual. Adjoining the original row and the corresponding column
to each minor gives a nonzero pivot. Both enlarged minors are
invertible and their column sets remain disjoint, contradicting
maximality of $t$.

Since $A$ is invertible, $\kappa-d_{L_0}$ of its rows form a basis
modulo $L_0$. By independence their coordinate representatives
occupy distinct columns. We complete them to a monomial matrix $M$
by assigning the remaining rows bijectively to the unused columns,
with one nonzero entry in each. All but at most $d_{L_0}$ rows of
$A-M$ lie in $L_0$, so $\rank(A-M)\le2d_{L_0}\le6t$.

In the original column order, each row of $G_0=[I,M^T]$ pairs an
opening with a later closing. We order the rows by their openings
and scale row $i$ to have entries $1,\beta_i$ at its endpoints,
with $\beta_i\ne0$. After the same operations on $G$, the all-ones
column $\mathbf 1$ still satisfies $G\mathbf 1=0$, and isotropy
gives $G\Lambda G^T=0$.

Since $\rank(G_0-G)\le6t$, we can take $u=6t$ and factor $G_0-G=XY$
through $\F^u$. We record the openings and the three matrices
\[
 X\in\F^{\kappa\times u},\qquad
 Y\in\F^{u\times 2\kappa},\qquad
 C_0=Y\Lambda G_0^T\in\F^{u\times\kappa}.
\]
Row $i$ of $XY$ sums to $1+\beta_i$ because $G\mathbf 1=0$.
To recover the closings, substitute $G=G_0-XY$ in $G\Lambda G^T=0$
and use $\Lambda^T=-\Lambda$ to obtain
\[
 G_0\Lambda G_0^T=XC_0-(XC_0)^T-XY\Lambda(XY)^T .
\]
Suppose two matchings with the same record first differ at a
closing assigned to row $i$ in one and row $j$ in the other.
Just before this position both rows are open in both matchings.
Only the order of their two closings changes in the $(i,j)$ entry
of $G_0\Lambda G_0^T$. The difference is $\pm2\beta_i\beta_j\ne0$ since $p$ is odd.
This contradicts the identity, whose right side depends only on the
record. Thus the record determines $G_0$ and the row space of $G=G_0-XY$.

There are at most $2^{2\kappa}=4^\kappa$ opening sets. The three
matrices contain $4\kappa u=24\kappa t$ field entries in all.
This gives at most $4^\kappa p^{24\kappa t}$ spaces for each $t$.

The choice of $\kappa$ and $m\ge p^{16}$ give $\kappa\ell\le m/2500$.
Since $49/50\le2^{-1/50}$, we have
$p^{24\kappa}(49/50)^m\le2^{24\kappa\ell-m/50}\le1$. Hence
\[
 \sum_{\mathcal V}W(\mathcal V)^m
 \le 4^\kappa H^{\kappa m}
       \sum_{t=0}^{\kappa}\big[p^{24\kappa}(49/50)^m\big]^t
 \le p^\kappa H^{\kappa m},
\]
where we used $(\kappa+1)4^\kappa\le p^\kappa$. The expected trace
is at most $p^{m+\kappa}H^{\kappa m}$. For nonsingular $J$, failure of
\eqref{norm} forces the trace above
$2^{2\kappa(a_m+e)}=H^{\kappa m}2^{2\kappa e}$. Markov's inequality
bounds the probability of this event by $p^{m+\kappa}2^{-2\kappa e}\le p^{-m}$,
since $2\kappa e\ge4m\ell$ and $\kappa\le m$.
\end{proof}

\section*{Statements and Declarations}

\bmhead{Data availability}
No datasets were generated or analyzed in this study.

\bmhead{Formal verification}
Theorem~\ref{thm:all} was formalized in Lean~4.30.0 as
\texttt{Delayed.delayedViolations}, including the algorithms for
both Choi matrices. Comparator checked the proof with the Lean
and Nanoda kernels. The check did not cover the entanglement and
dimension bounds in Sect.~\ref{sec:consequences}.

\bmhead{Use of artificial intelligence}
OpenAI's Codex assisted in developing the construction and proof,
writing the Lean formalization, drafting the manuscript and checking
the references.

\clearpage
\setlength{\bibsep}{2.4pt plus 1pt minus 1pt}

\end{document}